\documentclass[reqno]{amsart}
\usepackage{amssymb,mathtools,booktabs,tikz}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\usetikzlibrary{calc,arrows.meta}
\definecolor{deep}{HTML}{114D59}
\definecolor{warm}{HTML}{AD4127}
\definecolor{soft}{HTML}{D2EAE8}
\hypersetup{colorlinks=true,allcolors=blue!50!black,pdfauthor={Ilyas Bayramov and Nikolay Bogachev},
  pdftitle={Finite generation in the Johnson filtration}}
\newcommand{\I}{\mathcal I}
\newcommand{\K}{\mathcal K}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ext}{\bigwedge}

\newtheorem{thm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}

\newcommand{\IA}{\mathrm{IA}}
\newcommand{\IO}{\mathrm{IO}}
\newcommand{\exc}{\mathcal E}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\title[Finite generation in the Johnson filtration]{Finite generation in the Johnson filtration}
\author{Ilyas Bayramov}
\address[Ilyas Bayramov]{Higher School of Economics, Moscow, Russia}

\author{Nikolay Bogachev}
\address[Nikolay Bogachev]{University of Toronto Scarborough, Toronto, ON, Canada}

\date{December 17, 2026}
\begin{document}
\begin{abstract}
We prove finite generation of the genus-three Johnson kernel by constructing paths in the positive half of a Cayley graph of the Torelli group. Two faces of a bouquet on a genus-two subsurface yield the required pentagon relations. For every genus at least three we prove finite generation of the commutator subgroup of the Johnson kernel and of the third and fourth terms of both the Johnson filtration and the lower central series of the Torelli group. The first Betti numbers of the closed Johnson kernels in genera three, four and five are $307$, $1541$ and $4993$, respectively. We also characterize the Bieri--Neumann--Strebel invariant by vanishing of first cohomology with exponentially twisted unitary coefficients and apply this criterion to $\IA_3$ and $\IO_3$.
\end{abstract}
\maketitle

\section{Introduction}

Let $\Sigma_g$ be a closed oriented surface of genus $g\ge3$. Marking a point or removing an open disc gives $\Sigma_{g,*}$ or $\Sigma_g^1$, respectively. Mapping classes preserve orientation and fix the marked point or boundary pointwise. For each such surface $S$, let $\I(S)$ be the Torelli group, the kernel of the action on integral first homology, and let $\K(S)$ be the Johnson kernel, generated by separating twists. We write $\I_g$, $\I_{g,*}$ and $\I_g^1$ for the three Torelli groups and similarly for the Johnson kernels.

We use $[x,y]=xyx^{-1}y^{-1}$. For a group $A$ put $A'=[A,A]$ and let $\gamma_1 A=A$, $\gamma_{i+1}A=[A,\gamma_i A]$. If $\pi$ is the fundamental group of $S$, let $\mathcal J_j(S)$ be the kernel of the action on $\pi/\gamma_{j+1}\pi$, taken in the outer automorphism group in the closed unmarked case. With boundary we take a base point on the boundary. Thus $\mathcal J_1(S)=\I(S)$ and $\mathcal J_2(S)=\K(S)$ by Johnson's theorem \cite{JohnsonII,PutmanJohnson}.

Let $H=H_1(\Sigma_g,\Z)$ with intersection form $\langle\, ,\,\rangle$ and symplectic class $\omega=\sum_i A_i\wedge B_i$ for a symplectic basis $(A_i,B_i)$. Johnson's homomorphisms give the maximal torsion-free abelian quotients \cite{JohnsonI,JohnsonII,JohnsonIII,PutmanJohnson}
$$
  \I_g/\K_g=\ext^3 H/(\omega\wedge H),\qquad
  \I_g^1/\K_g^1=\I_{g,*}/\K_{g,*}=\ext^3 H.
$$
For the closed surface of genus three write $L_3=\I_3/\K_3$ for this torsion-free abelianization and $L_{3,F}=L_3\otimes_\Z F$ for its extension of scalars to a field $F$. The Bieri--Neumann--Strebel invariant $\Sigma^1(A)$ records the nonzero real characters of a finitely generated group $A$, up to positive scaling, for which the nonnegative part of a Cayley graph is connected.

\begin{thm}\label{thA}
For $S\in\{\Sigma_3,\Sigma_{3,*},\Sigma_3^1\}$, $\Sigma^1(\I(S))$ is the entire character sphere. In particular $\K(S)$ and $\I(S)'$ are finitely generated.
\end{thm}

Church, Ershov and Putman \cite[Theorem A]{CEP} proved finite generation of the Johnson kernel for $g\ge4$. Gaifullin \cite{Gaifullin} proved finite generation of its abelianization in genus three and raised related questions in Section~15. Pshenichnyi \cite{Pshenichnyi} proved finite generation of the abelianization of the genus-three Torelli commutator subgroup. In genus three the usual argument via commuting generators has a specific obstruction. Hain's calculation \cite[Theorem 4]{Hain} gives an isomorphism
$$
 \ext^2 H_1(\I_3,\Q)\longrightarrow (\gamma_2\I_3/\gamma_3\I_3)\otimes\Q
$$
induced by commutators. Thus commuting elements have dependent rational homology classes. A connected graph of commuting generators of nonzero height would force $H_1(\I_3,\Z)$ to have rank at most one, whereas its rank is fourteen. We obtain paths between generators by using five-letter words with central product. All the inequalities needed for one integral character reduce to a calculation on the $56$ triples of vertices of an octagon. Symplectic transvections then handle every character.

\begin{thm}\label{thB}
For $g\ge3$ and $S\in\{\Sigma_g,\Sigma_{g,*},\Sigma_g^1\}$, every group between $\K(S)'$ and $\K(S)$ is finitely generated. This applies in particular to $\mathcal J_3(S)$ and $\mathcal J_4(S)$. Every group between $\gamma_4\I(S)$ and $\I(S)$ is also finitely generated. The set
$$
 \{\eta\in\Hom(\K(S),\C^\times)\mid H^1(\K(S),\C_\eta)\ne0\}
$$
is finite and consists of torsion characters.
\end{thm}

Here $\C_\eta$ denotes the line on which $s$ acts by multiplication by $\eta(s)$. For the refinement from $\K(S)$ to $\K(S)'$ we use a feature of the action on $H_1(\K(S),\C)$. In the closed and pointed cases the orbit of any essential separating twist under any finite-index subgroup of the mapping class group spans this entire space. The argument requires unipotence of the Torelli action. In genus three we prove this independently of Theorem~\ref{thA}.

\begin{thm}\label{thC}
Write $M_3=H_1(\K_3,\C)$ and $J_3$ for the augmentation ideal of $\C[L_3]$. Then
$$
 J_3^2 M_3=0,\quad
 \dim(M_3/J_3 M_3)=91,\quad \dim J_3 M_3=216,\quad b_1(\K_3)=307.
$$
Moreover, some power of the integral augmentation ideal kills $H_1(\K_3,\Z)$.
\end{thm}

For comparison, Dimca, Hain and Papadima \cite{DHP} described the Alexander module in higher genus, and Morita, Sakasai and Suzuki \cite[Theorem 1.4]{MSS} computed it for $g\ge6$. We treat $g=4,5$ in Section~\ref{sec:small} and determine the effect of adding a marked point or boundary in Section~\ref{sec:pointed}. The central ingredient in genus three is the same genus-two subsurface used to construct the pentagons. Its disc-pushing subgroup contains a central fibre of order two in the abelianization.

We use a second description of $\Sigma^1$. For a unitary representation $U$ of a finitely generated group $A$ on a complex Hilbert space and a real character $h$, define a twist by the formula $(e^{-th}U)(s)=e^{-th(s)}U(s)$. Cohomology here is ordinary group cohomology.

\begin{thm}\label{thm:radial}
For a nonzero real character $h$ of $A$ the following are equivalent.
\begin{enumerate}
\item $[h]\in\Sigma^1(A)$.
\item For all sufficiently large $t$ and every unitary $U$ one has $H^1(A,e^{-th}U)=0$.
\item For some $t>0$ one has $H^1(A,e^{-th}U)=0$ for every unitary $U$.
\end{enumerate}
In the second assertion the threshold works on a neighbourhood of $h$. If the first assertion fails, there is a single separable unitary representation $U_h$ without nonzero finite-dimensional subrepresentations such that for every $t>0$ there is a nonzero class in $H^1(A,e^{-th}U_h)$ restricting to zero on every finitely generated subgroup of $\ker h$.
\end{thm}

The proof uses the components of the superlevel subgraphs of a Cayley graph. The same criterion applies to the kernels $\IA_n$ and $\IO_n$ of the actions of $\operatorname{Aut}(F_n)$ and $\operatorname{Out}(F_n)$ on the abelianization of a free group $F_n$. In rank three the proof uses two commuting families of automorphisms. They multiply one basis element on the left and on the right by words in the remaining letters.

\begin{thm}\label{thm:free}
For $n\ge3$, both $\IA_n'$ and $\IO_n'$ are finitely generated. Neither group is finitely presented when $n=3$. There is an isomorphism of abelian groups
$$
 H_1(\IA_n',\Z)\cong H_1(\IO_n',\Z)\oplus
 \Z^{\binom n2+(n^3-n)/3}.
$$
\end{thm}

For $n\ge4$ finite generation follows from Ershov and He \cite{EH}. In rank three Gaifullin \cite[Theorem B and Corollary 1.14]{Gaifullin} obtained finite generation for the abelianization of $\IO_3'$ and an infinite-rank obstruction in degree two.

In \cite{PaperII} we apply Theorem~\ref{thB} and Lemma~\ref{orbitspan} to the first cohomology of finite-index subgroups containing $\K_g'$. The genus-four periods computed there give rise to two $162$-dimensional components of character varieties in \cite[Theorem~1.1]{PaperIII}.

The argument for Theorem~\ref{thA} in Sections~\ref{sec:path}--\ref{boundary} uses only positive paths. Sections~\ref{sec:affine}--\ref{sec:pointed} compute homology, and Section~\ref{sec:derived} proves Theorem~\ref{thB}. Sections~\ref{sec:twists}--\ref{sec:freegroups} prove Theorems~\ref{thm:radial} and~\ref{thm:free}.

\subsection*{Acknowledgements}
We developed many of the main ideas of this paper during the first author's visits to the second author at the University of Toronto in July~2025 and December~2026. We thank the University of Toronto and the Fields Institute for their hospitality and the stimulating atmosphere they provided.

\setcounter{tocdepth}{1}
\tableofcontents

\section{Positive paths and pentagon relations}\label{sec:path}

\subsection*{Paths in the Cayley graph}
For a finite generating family of a group $G$ use edges $g\to gs^{\pm1}$ in its Cayley graph. The class of a nonzero real character $h$ lies in $\Sigma^1(G)$ if the subgraph on $h\ge0$ is connected. This condition is independent of the finite generating family. The BNS theorem \cite{BNS}, also \cite[Theorem 2.2]{CEP}, says that $N\supseteq [G,G]$ is finitely generated if and only if every nonzero real character vanishing on $N$ represents a point of $\Sigma^1(G)$.

\begin{lemma}\label{positive}
Suppose every generator has nonzero height. Orient each generator $x$ so that $h(x)>0$. If all the resulting vertices belong to one component of the subgraph on $h>0$, then $[h]\in\Sigma^1(G)$.
\end{lemma}
\begin{proof}
Choose a positive path for each pair of oriented generators. There is a uniform lower bound $\epsilon>0$ for the heights of vertices on these finitely many paths. Start with any path from $1$ to a vertex of nonnegative height. At each negative global minimum $v$ its two neighbours are $vx,vy$ with $x,y$ positive generators. Replace $vx,v,vy$ by the left translate by $v$ of the chosen path from $x$ to $y$. The new vertices have height at least $h(v)+\epsilon$. For precision, eliminate all vertices below $\min(0,m+\epsilon)$, where $m<0$ was the minimum at the start of the round, always replacing a current minimum. The number below this threshold strictly decreases. Finitely many rounds suffice, even for nondiscrete $h(G)$.
\end{proof}

\begin{lemma}\label{corner}
Suppose a word $w=s_1\cdots s_r$ of length $r\ge2$ in signed generators represents an element $z$ of height zero commuting with each of its letters. If the cyclic list of partial heights has a unique minimum, the two labels incident at this minimum, oriented positively, are joined by a positive path. If the word obtained by reversing all exponents in the same order also represents an element centralizing its letters, the same holds at a unique maximum.
\end{lemma}
\begin{proof}
Cyclically rotate $w$ to start at the minimum. It still represents $z$ and all proper nonempty prefixes have strictly positive height. Write $w=xuy^{-1}$, with $x,y$ positive. Starting at $x$, read $u$ to reach $zy$. From there read $w^{-1}$ to reach $zyz^{-1}=y$. The first part consists of proper prefixes. On the second part the heights are at least $h(y)$, since the partial heights of $w^{-1}$ are the partial heights of $w$ in reverse. Negating the exponents exchanges the extrema.
\end{proof}
A pair of commuting positive generators is the elementary case, with path $x,xy,y$. Repeated labels for the same group element are harmless throughout.

\subsection*{The octagon and its pentagons}
The two pentagon relations in Lemma~\ref{pent} will allow us to apply Lemma~\ref{corner} at both extrema. Here and in the next two sections, let $H=H_1(\Sigma_3,\Z)$ and let $\tau\colon\I_3\to L_3$ denote the Johnson homomorphism. Realize $\Sigma_3$ as the two-sheeted cover of a sphere branched over the counterclockwise vertices $0,\ldots,7$ of a convex octagon on a circle. For each four-element subset $U$ take a small disc neighbourhood of its convex hull, containing exactly those four branch points. Its boundary lifts to a bounding pair. Write $x_U$ for the product of the two opposite twists, with either choice of sign. The deck involution conjugates each $x_U$ to its inverse.

\begin{lemma}\label{gen}
The 70 labels $x_U$ generate $\I_3$. The 35 labels omitting vertex $7$ already suffice.
\end{lemma}
\begin{proof}
Orient the lifts $c_i$ of consecutive edges from $i$ to $i+1$ on a single chosen sheet over the interior, returning on the other. Consecutive curves intersect once with algebraic intersection $+1$. Indeed, in a local coordinate $z=w^2$, put the outgoing ray at angle zero and the ray to the previous vertex at angle $\theta\in(0,\pi)$. The two oriented tangents upstairs are $-e^{i\theta/2}$ and $1$. Nonconsecutive edges of the open chain have disjoint lifts.

The signs of the intersections give the orientation convention for a chain in \cite[Section~2]{JohnsonI}. A regular neighbourhood is determined by the cyclic orders at the crossings, which these signs fix. The first six curves $c_0,\ldots,c_5$ give the standard chain on $\Sigma_3$. Their neighbourhood is the double cover of a disc with seven branch points, with a disc as complement. Oriented smoothing along a run of edges gives the lift of the straight chord between the endpoints. Locally the smoothing joins the two segments on the chosen sheet through the interior sector and does the same on the other sheet. The rounded path can be straightened inside the polygon. Thus for $i<j<k<l\le6$ the lifts of the three chords $ij,jk,kl$ are exactly the three consecutive sums defining Johnson's straight subchain. A regular neighbourhood of this path downstairs expands to the hull disc without meeting other vertices. Its two boundary lifts give $x_{\{i,j,k,l\}}$ up to inverse. Now apply Johnson \cite[Section~2 and the paragraph preceding Theorem 3, p.~442]{JohnsonI}.
\end{proof}

Fix a triple $S$ and list the five other vertices $j_1,\ldots,j_5$ in cyclic order. The boundary of a small disc $D$ about the triangle $S$ lifts to a separating curve $\delta_S$. The preimage of $D$ is a torus with one boundary circle. Its complement $Y$ has genus two and one boundary circle, by the Euler characteristic formula for a double cover with five branch points. Write $t_S=T_{\delta_S}$ for the right Dehn twist.
\begin{lemma}[Two pentagons]\label{pent}
There are signs $\epsilon_j=\pm1$ and an integer $m$ such that
$$
 \prod_{r=1}^5 x_{S\cup\{j_r\}}^{\epsilon_{j_r}}=t_S^m,
 \qquad
 \prod_{r=1}^5 x_{S\cup\{j_r\}}^{-\epsilon_{j_r}}=t_S^m
$$
in the same order. Each factor commutes with $t_S$.
\end{lemma}
\begin{proof}
Choose $D$ smooth and convex, sufficiently close to the triangle. The segments from an interior point of the triangle to the five remaining vertices, truncated at $\partial D$, give disjoint spokes in the exterior disc. Their ends on $\partial D$ occur in the cyclic order of the vertices, since the radial projection of the circle from an interior point preserves cyclic order. For each $j$ thicken $D$ together with its spoke to $j$ and a small disc at $j$. The resulting disc lies inside a slightly larger neighbourhood of the convex hull of $S\cup\{j\}$. The intervening annulus is unmarked. The two lifts of its inner boundary therefore give the very curves defining $x_{S\cup\{j\}}$. The thickenings for different $j$ need not be disjoint. In particular we can represent all five bounding-pair maps on $Y$ away from its boundary.

Replace $D$ downstairs by a disc with just one branch point $q$. Upstairs this caps $Y$ by a disc, giving a genus-two surface $\widehat Y$ in which we mark the ramification point $p$ over $q$. Extend the five spokes across the new disc by disjoint radii meeting at $q$. The lift of a spoke is a simple loop $\alpha_j$ through $p$, since the two sheets meet over each endpoint. Take the entire new disc downstairs and append the thin strip ending at $j$ as before. This two-branch-point disc lifts to an annulus with core $\alpha_j$. Removing the open cap upstairs gives a pair of pants with third boundary $\delta_S$. Thus under
$$
 c\colon \Mod(Y)\longrightarrow\Mod(\widehat Y,p)
$$
each of the five chosen maps has image $\operatorname{Push}(\alpha_j)^{\pm1}$ by the point-pushing formula \cite[Section~2.1, Fig.~2]{PutmanJohnson}. Here we orient each loop once and for all.

The downstairs star is a tree containing all six branch points. Its complement in the sphere is an open disc and the double cover over that disc is trivial. Consequently the lifted bouquet has two disc faces. Near $p$ the covering map has local form $w\mapsto w^2$. Numbering the half-edges from $0$ to $9$ gives the cyclic order
$$
 j_1,j_2,j_3,j_4,j_5,\ j_1,j_2,j_3,j_4,j_5.
$$
The two half-edges of each loop are opposite. Traverse an edge and then take the next outgoing half-edge in the indicated cyclic order. The edge reversal adds five and the turn adds one modulo ten. The two face cycles are
$$
 (0,6,2,8,4),\qquad (5,1,7,3,9).
$$
Each reads the five labels $j_1,\ldots,j_5$ in that order, with opposite orientations on corresponding edges. In particular one signed product of the loops is trivial in $\pi_1(\widehat Y,p)$. Applying point pushing gives a signed product of the five mapping classes in $\ker c$. If the convention for pushing reverses products, invert the entire resulting word to restore the stated order and change all its signs.

The capping exact sequence \cite[Proposition~3.19]{FarbMargalit} gives $\ker c=\langle T_{\partial Y}\rangle$. Extending by the identity across the original one-holed torus gives the first product $t_S^m$, centralizing all five letters. Finally the deck involution of the original closed surface preserves orientation and $\delta_S$, so conjugation fixes $t_S$. It interchanges the two lifts for every four-point curve and therefore inverts each bounding-pair map individually. This yields the second equality, with both the same exponent $m$ and the same order of the letters.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.735, every node/.style={font=\small}]
\foreach \i in {0,...,7}{
 \coordinate (v\i) at ({90+45*\i}:1.70);}
\draw[black!38] (0,0) circle(1.7);
\foreach \j in {1,3,4,6,7}{\draw[deep, line width=1.05pt] (0,0)--(v\j);}
\filldraw[fill=soft,draw=deep,thick] (v0)--(v2)--(v5)--cycle;
\foreach \i in {0,...,7}{
 \fill (v\i) circle(.055);
 \node at ({90+45*\i}:2.04) {\i};}
\node[deep] at (-.20,.24) {$S$};
\draw[-{Stealth},black!50] (2.14,0)--(3.19,0);
\begin{scope}[xshift=5.45cm]
\foreach \i/\j in {0/1,1/3,2/4,3/6,4/7}{
 \draw[deep,thick] (0,0)--({90+72*\i}:1.55);
 \fill ({90+72*\i}:1.55) circle(.055);
 \node at ({90+72*\i}:1.90) {\j};}
\fill[warm] (0,0) circle(.075) node[below=2pt] {$q$};
\end{scope}
\draw[-{Stealth},black!50] (7.54,0)--(8.59,0);
\begin{scope}[xshift=11cm]
\draw[black!32] (0,0) circle(1.58);
\foreach \i/\j in {0/1,1/3,2/4,3/6,4/7,5/1,6/3,7/4,8/6,9/7}{
 \draw[deep] (0,0)--({90+36*\i}:1.58);
 \fill[deep] ({90+36*\i}:1.58) circle(.045);
 \node at ({90+36*\i}:1.92) {\j};}
\fill[warm] (0,0) circle(.075);
\draw[warm,very thick,-{Stealth}] (90:1.48)--(270:1.48) arc(270:306:1.48);
\end{scope}
\end{tikzpicture}
\caption{For $S=\{0,2,5\}$, cap the triangle and lift the star. At right we show the cyclic order at $p$, with one step of a face traversal. The diameter denotes pairing of opposite half-edges.}
\end{figure}

\section{A single character for the closed surface}

\subsection*{Heights of the letters}
Use the symplectic basis $A_i=c_0+c_2+\cdots+c_{2i-2}$ and $B_i=c_{2i-1}$ for $1\le i\le3$. Indeed the chain intersection matrix gives $\langle A_i,B_j\rangle=\delta_{ij}$ and the other pairings among the $A_i$ or among the $B_i$ vanish. Pairing with this basis gives $c_6=-A_3$. Put $r_0=0$ and $r_j=\sum_{i<j} c_i$. The lift of the chord $ij$ has class $r_j-r_i$ for $i<j$, by smoothing or by the two sheets over the intervening polygon.

For $U=\{i<j<k<l\}$, let $d_1,d_2,d_3$ be the three successive chord classes. The radical of their chain is generated by $d_1+d_3$, the class of a boundary lift up to sign. Indeed their neighbourhood retracts to the three-chain and this primitive class generates the radical in its homology. The genus-one part has symplectic pair $d_1,d_2$. The bounding-pair formula \cite[Section~2.4]{PutmanJohnson} gives, in $L_3$,
\begin{equation}\label{vol}
 \tau(x_U)=\pm d_1\wedge d_2\wedge d_3
 =\pm(r_j-r_i)\wedge(r_k-r_i)\wedge(r_l-r_i).
\end{equation}

Define $P:H\to\Z^3$ by the following columns in the order $A_1,A_2,A_3,B_1,B_2,B_3$,
$$
 P=(6I_3\mid M_0),\qquad
 M_0=\begin{pmatrix}-6&5&2\\ 5&4&-3\\ 2&-3&-2\end{pmatrix}.
$$
Symmetry of $M_0$ gives $(\ext^2 P)\omega=0$. Consequently $h_0=\ext^3P$ descends to $L_3$, where we identify $\ext^3\Z^3$ with $\Z$. We use the same notation for its pullback to $\I_3$. The eight points $p_j=P r_j$ are the columns of
\begin{equation}\label{points}
 \begin{pmatrix}
 0&6&0&-6&-1&-1&1&1\\
 0&0&5&11&15&9&6&6\\
 0&0&2&2&-1&5&3&-3
 \end{pmatrix}.
\end{equation}
By \eqref{vol}, the absolute height is the absolute determinant of the three differences in the corresponding tetrahedron.

\begin{lemma}\label{signs}
For $S=\{a<b<c\}$ the heights of one pentagon in Lemma~\ref{pent} are, up to overall sign,
$$
 h_j=(-1)^j\det(p_b-p_a,p_c-p_a,p_j-p_a),\qquad j\notin S .
$$
The exponent $j$ is the original octagon label.
\end{lemma}
\begin{proof}
Write $w_j=(r_b-r_a)\wedge(r_c-r_a)\wedge(r_j-r_a)$ in $L_{3,\Q}=L_3\otimes\Q$. These five vectors span a four-space. In fact the first two factors span a symplectic plane $D$ by the chord intersection calculation, and the differences $r_j-r_a$ for all eight $j$ span $H_\Q$. Wedging with the area element of $D$ embeds $D^\perp$ into $L_{3,\Q}$. To see injectivity, decompose $\omega=\omega_D+\omega_{D^\perp}$. If $\omega_D\wedge v=\omega\wedge u$ with $v\in D^\perp$, comparison of the components in $\ext^3 D^\perp$ and $D\otimes\ext^2 D^\perp$ gives $u_{D^\perp}=0$ and $u_D=0$, since $D^\perp$ is symplectic of dimension four.

Now $\sum_{j=0}^7(-1)^j r_j=-(c_0+c_2+c_4+c_6)=0$, so $\sum_{j\notin S}(-1)^j w_j=0$. By \eqref{vol}, after permuting the four vertices and changing the base vertex if needed, $\tau(x_{S\cup\{j\}})=\pm w_j$. The first pentagon therefore gives a relation with coefficients $\pm1$, since $\tau(t_S)=0$. Uniqueness forces the signs. Apply $\ext^3 P$.
\end{proof}

\subsection*{The finite check}
For each triple $S$, list the remaining labels $j_1<\dots<j_5$. Take cumulative sums, including the terminal zero and omitting the initial zero. Whenever a minimum or maximum occurs at $j_i$, join $S\cup\{j_i\}$ to $S\cup\{j_{i+1}\}$, with subscripts cyclic.
For $S=\{0,2,5\}$ we obtain
$$
\begin{array}{c|rrrrr}
 j&1&3&4&6&7\\ \hline
 h_j &-42&54&-42&10&20\\
 \text{partial sum}&-42&12&-30&-20&0 .
\end{array}
$$
The two edges in this example are $0125$--$0235$ and $0235$--$0245$. We retain all 70 formal labels, allowing repetitions of group elements.

\begin{center}
\begin{tikzpicture}[x=2.12cm,y=.035cm]
\draw[black!35,dashed] (0,0)--(5,0);
\draw[deep,very thick] (0,0)--(1,-42)--(2,12)--(3,-30)--(4,-20)--(5,0);
\foreach \x/\v/\labelpos in {0/0/above,1/-42/below,2/12/above,3/-30/below,4/-20/below,5/0/above}{
 \fill[deep] (\x,\v) circle(2pt) node[\labelpos=2pt,font=\small] {$\v$};}
\foreach \x/\v/\name in {0.5/-21/0125,1.5/-15/0235,2.5/-9/0245,3.5/-25/0256,4.5/-10/0257}{
 \node[font=\scriptsize,fill=white,inner sep=1.7pt,text=deep] at (\x,\v) {$\name$};}
\foreach \x/\v in {1/-42,2/12}{\draw[warm,line width=1.2pt] (\x,\v) circle(4pt);}
\end{tikzpicture}
\end{center}
For instance, rotating at the minimum gives the successive levels
$0,54,12,22,42,0$. The three middle letters give a path from height $54$ to height $42$ staying strictly positive. The return word in Lemma~\ref{corner} absorbs the possibly nontrivial central product.

\begin{prop}\label{check}
All 70 heights are nonzero. The five cyclic levels in every pentagon are distinct. Their least gap over all pentagons is $2$. The resulting graph with 112 edges is connected.
\end{prop}
\begin{proof}
We check the columns in \eqref{points} using only integers in Python 3.
\begin{footnotesize}
\begin{verbatim}
from itertools import combinations, accumulate
p = [(0,0,0),(6,0,0),(0,5,2),(-6,11,2),
     (-1,15,-1),(-1,9,5),(1,6,3),(1,6,-3)]
def D(a,b,c,j):
    x,y,z = [[p[t][i]-p[a][i] for i in range(3)] for t in (b,c,j)]
    return sum(x[i]*(y[i-2]*z[i-1]-y[i-1]*z[i-2]) for i in range(3))
N = range(8)
G = {u:set() for u in combinations(N,4)}
assert min(abs(D(*u)) for u in G) == 2
gaps = []
for S in combinations(N,3):
    J = [j for j in N if j not in S]
    U = [tuple(sorted(S+(j,))) for j in J]
    H = list(accumulate((-1)**j*D(*S,j) for j in J))
    assert H[-1] == 0 and len(set(H)) == 5
    gaps += [abs(a-b) for a,b in combinations(H,2)]
    for v in (min(H),max(H)):
        i = H.index(v)
        x,y = U[i],U[(i+1)%5]
        G[x].add(y); G[y].add(x)
assert min(gaps) == 2 and sum(map(len,G.values())) == 224
seen,front = set(),{(0,1,2,3)}
while front:
    seen.update(front)
    front = set().union(*(G[u] for u in front))-seen
assert seen == set(G)
\end{verbatim}
\end{footnotesize}
The successive breadth-first layers have sizes
$1,4,5,8,10,12,10,5,4,6,3,2$.
The file \texttt{checks/verify.py} also tests the signs by enumerating all $2^5$ choices for each triple.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thA} for the closed surface]
Lemmas~\ref{positive}, \ref{corner}, \ref{gen}, \ref{pent} and Proposition~\ref{check} show that $[h_0]$ and $[-h_0]$ lie in $\Sigma^1(\I_3)$. Both signs use the same undirected graph. All the inequalities used to construct it are strict, so the same proof works in open cones about both rays.

Here is why every nonzero real character can be moved into one of these cones. Write $P_i(w)=\langle w,v_i\rangle$ where
$v_i=6 B_i-\sum_j(M_0)_{ij} A_j$. The $v_i$ are independent and pairwise orthogonal for the symplectic form. For integers $n$ put
$$
 U_n(w)=w+n\sum_i\langle w,v_i\rangle v_i .
$$
These are integral symplectic automorphisms, with inverse $U_{-n}$. The class of $v_1\wedge v_2\wedge v_3$ in $L_{3,\R}$ is nonzero, since the volume of a Lagrangian maps nontrivially to the primitive quotient (extend a basis to a symplectic basis). Its $\Sp_6(\Z)$-orbit spans $L_{3,\R}$ by irreducibility of the primitive third exterior power and Zariski density. Thus for $\lambda\ne0$ on $L_{3,\R}$ there exists $A\in\Sp_6(\Z)$ with
$d=\lambda(Av_1\wedge Av_2\wedge Av_3)\ne0$.
Expansion in $n$ gives
$$
 n^{-3}\lambda\circ\ext^3(AU_n)\longrightarrow d\, h_0.
$$
Indeed the coefficient of degree three is the determinant of the three $P$-columns times $d$. Thus for large positive $n$ the transformed character works. Symplectic matrices lift to mapping classes, and equivariance of $\tau$ realizes this change by conjugation. The BNS invariant is automorphism invariant. Apply the BNS theorem.
\end{proof}

\section{One marked point or boundary component}\label{boundary}
Cap the boundary at the ramification point over vertex $7$. The Birman sequence for Torelli groups and the formula for the Johnson homomorphism on the disc-pushing subgroup give
$$
 1\longrightarrow D=\pi_1(U\Sigma_3)\longrightarrow
 \I_3^1\longrightarrow \I_3\longrightarrow1,\qquad
 \tau^1(\operatorname{Push}(\gamma))=[\gamma]\wedge\omega ,
$$
where $U\Sigma_3$ denotes the unit tangent bundle \cite[Lemma 2.8]{PutmanJohnson}.
If a character kills $D$, its direction belongs to $\Sigma^1$ by the closed case. Indeed lift a path of nonnegative height from the quotient and finish in the fibre using generators of the finitely generated kernel. The same lifting observation applies to a cyclic central kernel.

Suppose the character is nonzero on $D$. Take the 35 interior bounding pairs from Lemma~\ref{gen} which omit $7$. In the \emph{other} disc bounded by the circle draw a fan of seven disjoint arcs, with common endpoint $7$, going to $i=0,\ldots,6$. Their lifts are simple loops based at the ramification point over $7$. They generate the surface group, since the lifted star again has two disc faces. Each has nonzero homology, as any two meet transversely at their common base point after arranging distinct tangent directions downstairs. Choose framed pushes $u_i$ along them. Together with the boundary twist and the 35 bounding pairs these generate $\I_3^1$. For $i\notin U$ the exterior spoke misses the four-point disc, so
$$
 [u_i,x_U]=1\qquad (7\notin U,\ i\notin U).
$$
This bipartite graph is connected. Any two spokes have a common neighbour, and each four-subset has three neighbours.

Under $\Sp_6$ we have $\ext^3H_\R\cong L_{3,\R}\oplus H_\R$, with distinct irreducible constituents. Projection to the second factor is proportional to contraction. It is nonzero for each $u_i$, since contraction sends $h\wedge\omega$ to $2h$. It is also nonzero for each $x_U$, since contraction of the genus-one bounding-pair formula is, up to sign, its common nonseparating class. The linear span of the symplectic orbit of each such vector therefore contains the $H_\R$-summand. Our character is nonzero on that summand. Each required nonvanishing is a nonempty Zariski open condition on $\Sp_6$, so by irreducibility and density one integral symplectic change makes all 42 heights nonzero. Modulo the central boundary twist, Lemma~\ref{positive} now applies using the commuting edges. Lift back across the central kernel, on which the character is zero. The capping quotient from $\I_3^1$ to $\I_{3,*}$ maps the nonnegative subgraph for a pulled-back character onto the nonnegative subgraph downstairs. The corresponding map on Johnson kernels is onto because the two Johnson homomorphisms agree under capping. This proves Theorem~\ref{thA}.

\section{The restricted characteristic variety and integral nilpotence}\label{sec:affine}
We give a separate argument for homology. It uses neither the pentagons nor finite generation of $\K_3$. The useful point is that the centre of the disc-pushing group is torsion in its abelianization. This is the same Euler-class mechanism used in the study of finite-index subgroups of Torelli groups \cite[Section~6]{PutmanJohnson}.

\begin{lemma}\label{vanish}
Let $k$ be a field of characteristic different from $2$. For every nontrivial multiplicative character $\chi:L_3\to k^\times$ one has
$$
 H^1(\I_3,k_\chi)=0.
$$
\end{lemma}
\begin{proof}
View a cocycle $b$ as the action $z\mapsto\chi(u)z+b(u)$, abbreviating $\chi\circ\tau$ to $\chi$. For a separating twist $T$ this is a translation. On the genus-two side of its curve, the disc-pushing group $\pi_1(U\Sigma_2)$ maps into $\I_3$ by extension, taking the central fibre to $T^{\pm1}$. Indeed these pushes act trivially on the homology of the genus-two side and fix the other side. If its image contains $u$ with $\chi(u)\ne1$, the translation preserves the unique fixed point of $u$ by commutation and is trivial. Otherwise $b$ is additive on the image. The fibre has order two in the abelianization of $\pi_1(U\Sigma_2)$, by the Euler number $2-2\cdot2=-2$ of the circle bundle. In either case $b(T)=0$.

Separating twists generate $\K_3$ \cite{JohnsonII}, so the action factors through $L_3$. An abelian group of affine maps containing an element with a unique fixed point fixes that point globally. This makes $b$ a coboundary.
\end{proof}

Thus the restricted characteristic variety of the closed genus-three Torelli group, namely the set of characters $\chi\in\Hom(L_3,\C^\times)$ with $H^1(\I_3,\C_\chi)\ne0$, is $\{1\}$. This gives strict inclusion in the tangent-cone theorem of Dimca and Papadima \cite[Lemma~6.6 and Theorem~4.4]{DP}. Indeed the tangent cone is zero. The degree-one resonance variety consists of those $a\in H^1(\I_3,\C)$ for which the kernel of $a\smile-\colon H^1\to H^2$ strictly contains $\C a$. The bracket isomorphism in the introduction makes every such cup product zero by the five-term sequence for abelianization. The resonance variety is therefore the entire $14$-dimensional space.

\begin{prop}\label{integral}
For $M_{3,\Z}=H_1(\K_3,\Z)$ and $J_{3,\Z}\subset R=\Z[L_3]$ the augmentation ideal, $J_{3,\Z}^n M_{3,\Z}=0$ for some $n$.
\end{prop}
\begin{proof}
$M_{3,\Z}$ is a finitely generated $R$-module. Indeed, take a finite-rank free group mapping onto $\I_3$ and finitely many relators presenting its quotient $L_3$ on that family. Their images normally generate $\K_3$, hence generate $M_{3,\Z}$ over $R$.

Take a maximal ideal $\mathfrak m$ in the support, put $k=R/\mathfrak m$, and let $\chi:L_3\to k^\times$ be the residual character. Nakayama gives a nonzero $R$-map $M_{3,\Z}\to k_\chi$. If $\chi$ is nontrivial then $H^i(L_3,k_\chi)=0$ in all degrees, since some central element acts by a scalar different from one. Inflation--restriction gives
$$
 H^1(\I_3,k_\chi)\cong\Hom_R(M_{3,\Z},k_\chi).
$$
Lemma~\ref{vanish} thus deals with all characteristics except two. In characteristic two use Gaifullin's Theorem E \cite{Gaifullin}, which gives nilpotence on restriction to $4L_3$. Thus $\chi(v)^4=1$ for all $v\in L_3$, forcing $\chi(v)=1$ in this field too.

Consequently $J_{3,\Z}$ lies in all maximal ideals over $\operatorname{Ann}_R M_{3,\Z}$. The ring $R$ is Jacobson and Noetherian, so $J_{3,\Z}\subseteq\sqrt{\operatorname{Ann}_R M_{3,\Z}}$ and some power annihilates $M_{3,\Z}$. The exponent here is unspecified.
\end{proof}

\section{The first Betti number in genus three}\label{sec:cas}
Use partitions in orthogonal coordinates for $\Sp_6$, writing $[abc]$ for the irreducible module of highest weight $(a,b,c)$ with trailing zeros omitted. Set
$$
 V=[111]=L_{3,\C},\qquad W=[22],\qquad U=[311].
$$
Write $\mathfrak t=\gr_\bullet(\I_3)\otimes\C$ for the Lie algebra of the lower central series. Hain \cite[Theorem 4 and Section~9]{Hain} proves that the Malcev Lie algebra is isomorphic to the degree completion of $\mathfrak t$ and that
$$
 \mathfrak t_1=V,\qquad\mathfrak t_2=\ext^2 V=\C\oplus W,
 \qquad \mathfrak t_3=U.
$$
The trivial line in degree two is central. These are the only low-degree structural facts needed. In particular no quadratic presentation hypothesis is available here.

By Lemma~\ref{vanish} and \cite[Theorem C]{DHP}, the complex Alexander module $M_3$ is isomorphic as a $\Sym(V)$-module, via logarithmic coordinates, to
$$
 B=\mathfrak t'/\mathfrak t'',\qquad
 B_q=(\mathfrak t'/\mathfrak t'')_{q+2}.
$$
The homology version of the vanishing hypothesis follows by duality with the inverse character. Here $\mathfrak t'=[\mathfrak t,\mathfrak t]$ and $\mathfrak t''=[\mathfrak t',\mathfrak t']$. The $V$-action is by brackets. Since $\mathfrak t$ is generated by $V$, this module is generated by $B_0$. We have $B_0=\C\oplus W$ and $B_1=U$. The remaining issue is whether the next component vanishes.

\begin{lemma}\label{cas}
$B_2=0$.
\end{lemma}
\begin{proof}
Dualizing the surjections $V\otimes B_q\to B_{q+1}$ and using self-duality, one obtains
$$
 B_2^*\ \subseteq\
 (V\otimes U)\ \cap\ (\Sym^2 V\otimes W)
 \quad\text{inside }V\otimes V\otimes W .
$$
Here $U$ is embedded in the last two factors by the dual bracket. The trivial line of $B_0$ drops out by centrality. Symmetry in the first two factors follows from the commuting actions of $V$ on $B$.

Normalize the Casimir on a module of highest weight $\mu$ to act by
$c(\mu)=(\mu,\mu+2\rho)$ with $\rho=(3,2,1)$ and orthonormal coordinates. Let $C_{ij}$ denote the diagonal Casimir on a pair of factors and put $\Omega_{ij}=(C_{ij}-C_i-C_j)/2$. We have
$$
 c(V)=15,\qquad c(W)=28,\qquad c(U)=35.
$$
Every vector $t$ in the intersection satisfies $\Omega_{23}t=-4t$ and, by symmetry, $\Omega_{13}t=-4t$. Hence
$$
 C_{123}t=(C_{12}+C_3+2\Omega_{13}+2\Omega_{23})t
          =(C_{12}+12)t .
$$
Now $\Sym^2 V=[222]\oplus[2]$, with Casimirs $36,16$. Indeed the Cartan product has dimension $84$, and the symplectic action embeds the adjoint module of dimension $21$ into $\Sym^2 V$. These exhaust its dimension. The alternating form on $V$ is induced by the wedge pairing on primitive trivectors. The possible total Casimirs are therefore $48,28$.

For comparison, all constituents of $V\otimes U$ occur once and are listed below.
$$
\begin{array}{c|rrrrrrrr}
 \mu&422&420&400&222&220&200&321&310\\ \hline
 c(\mu)&60&52&40&36&28&16&42&32\\
 \dim[\mu]&1078&924&126&84&90&21&512&189
\end{array}
$$
To reproduce the decomposition by the Weyl character formula, add the fourteen weights of $V$, the eight sign triples $(\pm1,\pm1,\pm1)$ and the six $\pm e_i$, to $(3,1,1)+\rho=(6,3,2)$. Discard singular terms, sort into the positive chamber with the sign of the Weyl element, and subtract $\rho$. Two terms are singular and the terms with resulting weights $411$ and $211$ cancel in pairs.

Only the unique $W=[220]$ could survive. Contraction of the first two slots by the alternating form defines a nonzero equivariant map $V\otimes U\to W$. Indeed any nonzero tensor in $U\subset V\otimes W$ has nonzero contraction with some vector in $V$. By multiplicity one the map is injective on the $W$-summand, while it vanishes on $\Sym^2 V\otimes W$. This proves the lemma.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thC}]
All $B_q$ for $q\ge2$ vanish by generation. The augmentation filtration agrees under the logarithm with the filtration by polynomial degree because $\log(1+x)$ is $x$ times a unit in the completion. Thus $J_3^2M_3=0$ and
$$
 \dim M_3=\dim\ext^2 V+\dim U=\binom{14}{2}+216=307 .
$$
The action of $\I_3$ on $M_3$ is nontrivial. The two dimensions describe its associated graded pieces, without asserting that the action on $M_3$ factors through $\Sp_6$. Proposition~\ref{integral} supplies the integral assertion.
\end{proof}

\section{The first Betti number in genera four and five}\label{sec:small}

For a closed surface let $J_g$ denote the augmentation ideal in
$\C[\I_g/\K_g]$ and put $M_g=H_1(\K_g,\C)$. We retain the partition notation of Section~\ref{sec:cas}, now for $\Sp_{2g}$.

\begin{prop}\label{prop:small}
For $g=4,5$ one has $J_g^2 M_g=0$. The dimensions are
$$
\begin{array}{c|rrr}
 g&\dim M_g/J_g M_g&\dim J_g M_g& b_1(\K_g)\\ \hline
 4&309&1232&1541\\
 5&781&4212&4993
\end{array}
$$
\end{prop}

\begin{proof}
Apply \cite[Theorems A and C, Corollary 3.5]{DHP} to identify the Alexander module in logarithmic coordinates with the infinitesimal one $B$, graded as in Section~\ref{sec:cas}. Put $V=[111]$, $W=[22]$ and $U=[311]$. By \cite[Proposition 7.3 and Corollaries 7.4 and 7.6]{Hain}, the first three graded pieces of the Torelli Lie algebra are $V$, $\C\oplus W$ and $U$. The bracket of $V$ with the trivial line vanishes by equivariance. Thus $B_0=\C\oplus W$, $B_1=U$, and it suffices to prove that
$$
 (V\otimes U)\cap(\Sym^2 V\otimes W)=0
 \quad\text{inside } V\otimes V\otimes W ,
$$
using the dual bracket to embed $U$ in $V\otimes W$.

\smallskip\noindent\emph{Possible summands.}
Write $c(\lambda)=\sum_{i=1}^g\lambda_i(\lambda_i+2g+2-2i)$. As before, a tensor $v$ in the intersection satisfies
$$
 \Omega_{13}v=\Omega_{23}v=(2-2g)v,\qquad
 C_{123}v=(C_{12}+12)v .
$$
Indeed the three Casimirs $c(V),c(W),c(U)$ are $6g-3,8g+4,10g+5$. The constituents of $\Sym^2 V$ are $[2],[211],[222]$ in genus four, with the additional $[21111]$ in genus five. Each occurs once and their Casimirs are distinct within each genus. Consequently a summand $[f]$ of the intersection must lie in $[d]\otimes W$ for a unique $[d]\subset\Sym^2 V$ with $c(f)-c(d)=12$. It must also occur in $V\otimes U$. The table lists all such pairs, the multiplicity $m$ in $[d]\otimes W$ and a matrix of evaluations defined below.
$$
\begin{array}{c|cc|c|c}
 g&d&f&m&\text{matrix}\\ \hline
 4&2&211&1&(168)\\
 4&211&2211&2&\left(\begin{smallmatrix}384&0\\-96&-48\end{smallmatrix}\right)\\[2pt]
 5&21111&3111&2&\left(\begin{smallmatrix}192&-192\\-576&-576\end{smallmatrix}\right)\\[2pt]
 5&21111&222&1&(512)
\end{array}
$$
The script \texttt{checks/small\_ranks.py} reproduces both calculations. To obtain the table, take the weights of the standard module $H$ and form characters by the rules
$$
 V=\ext^3 H-H,\qquad W=\Sym^2(\ext^2 H-\mathbf 1)-\ext^4 H
$$
in the representation ring. For the second identity, $\Sym^2(\ext^2 H)$ decomposes into $\ext^4 H$ and the kernel of wedging. The latter has constituents $[22],[11],\mathbf 1$. Equivalently one can verify the identity directly by the following Weyl character calculation. For each weight $\mu$ of a module $E$, counted with multiplicity, move $\lambda+\rho+\mu$ to the dominant chamber by a signed permutation, discarding singular terms. Subtract $\rho=(g,\ldots,1)$ and count the result with the determinant of the signed permutation. This gives the constituents of $[\lambda]\otimes E$. We use this rule with $\lambda=0$ for $\Sym^2 V$ and to check $W$, then with $\lambda=(3,1,1)$ for $V$ and $\lambda=d$ for $W$.

\smallskip\noindent\emph{Excluding the summands.}
Equip tensor powers of $H$ with the Hermitian form for which a symplectic basis $e_1,\ldots,e_g,f_1,\ldots,f_g$ is orthonormal in $H$. This form is invariant under the compact symplectic group. Use signed indices $i,-i$ for $e_i,f_i$. A tuple denotes a wedge of these vectors in the specified order. In each triple $(x,y,z)$ below, $x,y$ are primitive trivectors and $z$ is a decomposable isotropic bivector. Hence $z\otimes z$ belongs to $W$ by the highest weight construction. The indices in $y$ and $z$ together contain no opposite pair. It follows that $y\otimes z\otimes z$ has weight of $\ell^1$-norm seven, whereas all weights of $U$ have norm at most five. In particular $x\otimes y\otimes z\otimes z$ is orthogonal to $V\otimes U$.

Let $P_d$ act on the first two factors by the polynomial
$$
 P_d=\prod_{\substack{[a]\subset\Sym^2 V\\a\ne d}}
 \left(\Omega_{12}-\frac{c(a)-2c(V)}2\right).
$$
On $\Sym^2 V$ this is a nonzero multiple of the orthogonal projection to $[d]$. The inner product of a symmetric tensor with $x\otimes y+y\otimes x$ is twice its inner product with $x\otimes y$. Therefore any vector of the intersection of type $[f]$ is orthogonal to
\begin{equation*}
 P_d(x\otimes y+y\otimes x)\otimes z\otimes z
 \tag{$*$}
\end{equation*}
and to its compact symplectic orbit. We show that the spans of these orbits together contain the entire $[f]$-isotypic component of $[d]\otimes W$.

Embed each wedge in the tensor power by the unnormalized alternating sum. Number the ten slots of $(*)$ from $0$ to $9$. A row functional first pairs specified slots by the symplectic form, with $\langle e_i,f_i\rangle=1$. Renumber the unused slots from zero in increasing order. For each indicated block of $k$ indices take the determinant of the first $k$ positive coordinates of its vectors, then multiply these determinants. The block sizes are the column lengths of $f$. Thus the functional transforms on its arguments by the character $f$ of the lower triangular Borel in the order $e_1,\ldots,e_g,f_g,\ldots,f_1$. It kills all irreducibles other than $[f]$ and factors on each copy through its one-dimensional highest weight quotient by the lower unipotent action. Consequently a matrix of evaluations of rank $m$ proves the asserted spanning property by complete reducibility.

Each line gives one column triple and one row functional, in order within a fixed $f$. In the last two columns digits specify slots and commas separate pairs or blocks.
$$
\begin{array}{c|r@{\quad}r@{\quad}r|l|l}
 f&x&y&z&\text{pairs}&\text{blocks}\\ \hline
 211&(-4,-2,-1)&(1,3,4)&(1,2)&03,14,26&012,3\\
 2211&(4,-2,-1)&(1,2,3)&(1,2)&03,16&0123,45\\
     &(2,-3,-1)&(1,2,4)&(1,3)&03,16&0134,25\\
 3111&(4,-5,-2)&(1,3,5)&(1,2)&06,37&0124,3,5\\
     &(1,-5,-2)&(3,4,5)&(1,2)&06,38&0123,4,5\\
 222 &(3,-2,-1)&(1,2,3)&(1,2)&06,37&012,345
\end{array}
$$
For explicit evaluation, $\Omega_{12}$ on the trivectors is the sum over the nine cross pairs of slots of the operators
$$
 u\otimes v\longmapsto v\otimes u-
 \langle u,v\rangle\sum_{i=1}^g(e_i\otimes f_i-f_i\otimes e_i).
$$
Indeed on two standard factors this has eigenvalues $1,-1,-(2g+1)$ on $[2],[11],\mathbf 1$, respectively, as does the mixed Casimir. The sum follows from the tensor product action. This computation can be performed on exterior monomials before alternating, since the sum commutes with permutations within each group of three slots.

The four matrices above have determinants $168,-18432,-221184,512$. Thus no candidate summand survives. Generation by $B_0$ gives $B_q=0$ for every $q\ge2$. The Weyl dimension formula gives $(\dim W,\dim U)=(308,1232)$ and $(780,4212)$, respectively, proving the assertion.
\end{proof}

\section{First homology after marking a point}
\label{sec:pointed}

Write $\K_g,\K_{g,*},\K_g^1$ for the Johnson kernels of a closed surface, the surface with a marked point, and the surface with one boundary circle. Let $D=\pi_1(\Sigma_g,*)$ and $p:\K_{g,*}\to \K_g$ forget the point. Homology has rational coefficients throughout this section.

\begin{prop}\label{thm:pointed}
Suppose $g\geq 3$ and $B\leq \K_g$ contains a nonzero power of every twist about a curve bounding a one-holed torus. For $L=p^{-1}(B)$ there is a natural exact sequence
$$
 0\longrightarrow (\gamma_2D/\gamma_4D)\otimes\mathbb Q
 \longrightarrow H_1(L)\longrightarrow H_1(B)\longrightarrow 0 .
$$
Moreover $H_2(L)\to H_2(B)$ is onto. The full preimage of $L$ in $\K_g^1$ contributes one additional rational generator in degree one.
\end{prop}

\begin{proof}
Point pushing restricts the Johnson homomorphism to $h\mapsto h\wedge\omega$ on $H=D^{\mathrm{ab}}$, with $\omega$ the symplectic class. This injection accounts for exactly the indeterminacy of the closed Johnson homomorphism. Hence
$1\to D'\to L\to B\to 1$ is exact
(\cite[Lemma~2.8 and Section~2.4]{PutmanJohnson}).
The full point-pushing group $D$ normalizes $L$ since it preserves $\K_{g,*}$ and projects trivially.

Consider $M=H_1(D')_L$ over $R=\mathbb Q[H]$, with augmentation ideal $J$. Write $m_{xy}$ for the class of $[x,y]$, and $X$ for the image of $x$ in $H$. The module is finitely generated by commutators of generators of $D$. It is also generated by $m_{xy}$ for geometric handle pairs by \cite[Lemma~2.6]{PutmanJohnson}.

Choose a geometric basis with handle $(x,y)$ and an outside generator $z$. A power of the twist around this handle belongs to $L$. With the point outside, it conjugates $x,y$ by $[x,y]^r$ for some $r\ne0$ and fixes $z$. Applying it to $[x,z]$ gives
$$
 (X-1)(Z-1)m_{xy}=0,
$$
since the difference in $M$ is $r(1-Z)(1-X)m_{xy}$. The identity holds for every such basis.

We first show $J^sM=0$ for some $s$. Specialize at any nontrivial complex character of $H$. If both the handle and its complement have nontrivial character, the displayed identity kills $m_{xy}$ after interchanging generators if needed. If the handle has trivial character, take $T$ with nontrivial character in the commutator identity
$$
 (T-1)m_{xy}=(X-1)m_{ty}-(Y-1)m_{tx}.
$$
If only the handle has nontrivial character, all remaining handle classes vanish and their sum with $m_{xy}$ is zero by the surface relation. Thus every nontrivial fibre vanishes. Finite generation, Nakayama's lemma and the Nullstellensatz give the claim.

For the degree-two calculation use the associated graded ring of $\Q[H]$ for the augmentation filtration, which is $\Sym(H_\Q)$ since $H$ is free abelian. The commutator identity above follows by writing the commutators in $D'/D''$ and using $[ab,c]=a[b,c]a^{-1}[a,c]$. It therefore persists after passage to $M$ and to this associated graded ring.

We next compute $J^2M/J^3M$. Use lower-case letters for linear forms $X-1$ modulo $J^2$ and $[x,y]$ for $m_{xy}$ modulo $JM$, bilinear by the commutator identities. All integral symplectic bases lift to geometric bases. For two handles $(x,y),(u,v)$ put $m_i=[x,y]$, $m_j=[u,v]$. We have $xu m_i=xv m_i=0$. Replacing the handles by $(x,y+u),(u,v+x)$ gives $xu[x,u]=0$. Replacing $u$ by $u+x$ in this last identity (with $y$ replaced by $y-v$) gives $x^2[x,u]=0$. Expanding $x(v+x)[x,y+u]=0$ now gives
$$
 xv[x,u]=-x^2m_i,\qquad xu[x,v]=x^2m_i,
$$
where the second equality uses $(v,-u)$ in place of $(u,v)$. The commutator identity yields $x^2m_j=2x^2m_i$. Summing over all handles gives $(2g-1)x^2m_i=0$. Thus every square from either summand of the handle splitting annihilates $m_i$, by extending primitive vectors to symplectic bases. Polarization and the mixed twist relation give $J^2M=J^3M$, hence $J^2M=0$.

Consequently $M$ is a quotient of $(\gamma_2D/\gamma_4D)\otimes\mathbb Q$. Conversely $L$ acts trivially on $D/\gamma_3 D$, so $L'$ acts trivially on $D/\gamma_5D$ by the Andreadakis identities. An inner automorphism from $D'$ acting trivially there has zero class in $(\gamma_2D/\gamma_4D)\otimes\mathbb Q$. Indeed, by Labute's theorem \cite{Labute} the rational graded Lie algebra of $D$ is free modulo $\omega=\sum[a_i,b_i]$ and is centreless. In its enveloping algebra the words avoiding $a_1b_1$ form a basis by rewriting this leading word, which has no self-overlap. Multiplication on either side by $a_2,b_2$ creates no forbidden word, so their common centralizer consists of scalars. Thus the composite from $(\gamma_2D/\gamma_4D)\otimes\mathbb Q$ through $M$ to $H_1(L)$ is injective. The five-term sequence gives both assertions.

Finally the kernel of capping to a marked point is generated by the boundary twist. It conjugates the free surface group by its boundary word, detected in Johnson degree two by $\pm\operatorname{ad}\omega\ne0$. This homomorphism on the second Johnson subgroup detects the twist in rational homology.
\end{proof}

\begin{cor}
Proposition~\ref{thm:pointed} applies to every finite-index subgroup of $\K_g$, to the subgroup generated by all $k$-th powers of genus-one separating twists ($k\geq1$), and to $B=\mathcal I_g'$ with $L=\mathcal I_{g,*}'$. Indeed the last subgroup maps onto $B$ and contains $D'$, while Johnson's abelianization theorem puts squares of separating twists in $B$. For $n=2g$ the kernel in degree one has dimension
$$
 \binom n2-1+\frac{n^3-n}{3}-n ,
$$
by the free Lie ranks and the relations $\omega,[H,\omega]$. In genus three the contributions are $78$ for a point and $79$ for one boundary circle. In particular the computations give
$$
 \begin{array}{c|rrr}
 g & b_1(\K_g)& b_1(\K_{g,*})& b_1(\K_g^1)\\ \hline
 3&307&385&386\\
 4&1541&1728&1729\\
 5&4993&5357&5358
 \end{array}
$$
For $g\ge6$ see also \cite[Theorems 3.1 and 3.2]{FaesMassuyeau}.
\end{cor}

\section{The derived subgroup of the Johnson kernel}\label{sec:derived}

From now on $g\ge3$. We first treat $S=\Sigma_g$ and $S=\Sigma_{g,*}$. In either case write $\Gamma$ for the corresponding mapping class group and $M(S)=H_1(\K(S),\C)$. The group $\K(S)$ is finitely generated by Theorem~\ref{thA} and \cite[Theorem A]{CEP}, using the capping quotient in the pointed case. In particular $M(S)$ is finite-dimensional. We first describe the $\I(S)$-coinvariants $M(S)_{\I(S)}$ of $M(S)$.

\begin{lemma}\label{coinvar}
A power of the augmentation ideal of $\C[\I(S)]$ annihilates $M(S)$. As algebraic symplectic representations,
$$
 M(S)_{\I(S)}\cong
 \begin{cases}
 \C\oplus [22] &\text{for the closed surface},\\
 \C\oplus [22]\oplus [11]&\text{for one marked point}.
 \end{cases}
$$
The class of every essential separating twist has nonzero projection to every summand.
\end{lemma}
\begin{proof}
For a closed surface, unipotence follows from Theorem~\ref{thC} in genus three and \cite[Corollary 3.5]{DHP} in higher genus. The map
$$
 (\gamma_2\I_g/\gamma_3\I_g)\otimes\C\longrightarrow
 H_1(\K_g,\C)_{\I_g}
$$
is an isomorphism. Indeed, compare the five-term homology sequences for the kernels $\I_g'$ and $\K_g$ in $\I_g$. The map between the two abelian quotients has finite kernel by \cite{JohnsonIII}, so induces isomorphisms on their first and second homology over $\C$. The degree-two computation of Hain \cite[Theorems 3 and 4]{Hain} identifies the left side with $\C\oplus [22]$.

The projection to the trivial summand is detected by Morita's invariant homomorphism on $\K_g$, whose value on a twist cutting off genus $h$ is a fixed nonzero multiple of $h(g-h)$, see \cite[Section~3.1]{FaesMassuyeau}. To detect $[22]$, consider the following test on any twist $T$.
Choose standard surface
generators $a_i,b_i$ adapted to the cut, with the first handle inside
and the second outside. Take a base point outside and choose paths so
that a lift of $T$ conjugates the generators inside by the boundary
word or its inverse and fixes the generators outside. Map the surface
group $\pi$ onto a free group $F=\langle x,y\rangle$ by
$$
 q:(a_1,b_1,a_2,b_2)\longmapsto(x,y,y,x),
$$
killing the remaining generators. The surface relation maps to
$[x,y][y,x]=1$. Put $w=a_1b_2^{-1}$, so $q(w)=1$.

For $k\in\K_g$ choose a lift $\widetilde k\in\operatorname{Aut}(\pi)$
acting trivially on $\pi/\gamma_3\pi$. Such lifts exist by the
definition of the closed Johnson kernel. Define
$$
 \varphi(k)=q(\widetilde k(w))\pmod{\gamma_4 F}
                  \ \in\ \gamma_3F/\gamma_4F .
$$
Another lift changes $\widetilde k(w)$ by conjugation, which does not
affect its image in this quotient. For clarity, the map
$u\mapsto\widetilde k(u)u^{-1}\bmod\gamma_4\pi$ is a homomorphism
from $\pi$ to the central subgroup $\gamma_3\pi/\gamma_4\pi$ of
$\pi/\gamma_4\pi$. Hence it depends only on the homology class of $u$.
These homomorphisms add under composition of the chosen lifts since the
lifts act trivially on $\gamma_3\pi/\gamma_4\pi$. Conjugating a lift by
a Torelli element changes neither the input homology class nor the
output in the third graded piece. Evaluating at $w$ and applying $q$
therefore gives an $\I_g$-invariant homomorphism $\varphi$.

We have $\varphi(T)=\pm[[x,y],x]\ne0$ in the free Lie algebra in
degree three. A twist of the same type cutting off a set of handles
avoiding both handles $1,2$ gives zero. Such a choice is possible since
the smaller side of $T$ has genus at most $g-2$. Thus the image of
$[T]$ in $H_1(\K_g,\C)_{\I_g}$ is not invariant under the symplectic group.
It has nonzero projections onto both irreducible summands.

For a marked point, Proposition~\ref{thm:pointed} exhibits $M(\Sigma_{g,*})$ as an extension of the closed module by $(\gamma_2D/\gamma_4D)\otimes\C$ for $D=\pi_1(\Sigma_g,*)$. The Torelli action on the kernel is trivial on the two successive lower central quotients, since their Lie ring is generated in degree one. Thus a power of the augmentation ideal annihilates the extension. In the coinvariants the inner automorphisms from $D$ kill $\gamma_3D/\gamma_4D$. Right exactness therefore leaves at most
$$
 [11]=\ext^2 H_\C/\C\omega
$$
in the kernel of the map from the pointed coinvariants onto the closed ones. These coinvariants are algebraic as symplectic representations. Indeed, the five-term argument applies equally to $\I_{g,*}$ and $\K_{g,*}$, so the bracket exhibits the coinvariants as a quotient of $\ext^2 H_1(\I_{g,*},\C)$. Johnson's calculation identifies $H_1(\I_{g,*},\C)$ with $\ext^3 H_\C$ (the boundary twist dies rationally). The kernel of this quotient is invariant under the Zariski dense integral symplectic group, and hence under the complex group.

To show that $[11]$ occurs and to test every twist, start on $\Sigma_g^1$ with base point on the boundary and free group $F$ of rank $2g$. The second Johnson homomorphism sends $k\in\K_g^1$ to
$$
  \tau_2(k)([x])= k(x)x^{-1}\pmod{\gamma_4F}
       \quad\text{in }\gamma_3F/\gamma_4F=\operatorname{Lie}_3 H .
$$
It is additive and equivariant, by the same centrality calculation as for $\varphi$. On the third part of the free Lie algebra define the symplectic contraction
$$
 C([u,[v,w]])=\langle u,v\rangle w-\langle u,w\rangle v
                          -2\langle v,w\rangle u .
$$
It is alternating in $v,w$ and the cyclic sum is zero, so it respects the Jacobi identity. If $A\subset H$ corresponds to the genus-$h$ side of a separating curve away from the boundary, partial conjugation gives $\tau_2(T)(x)=\pm[\omega_A,x_A]$, with $x_A$ the symplectic projection of $x$ to $A$ and $\omega_A$ its symplectic bivector. Substitution gives
$$
 C\big(\tau_2(T)(x)\big)=\pm(2h+1)x_A .
$$
Identify $\operatorname{End}(H_\C)$ with $H_\C\otimes H_\C$ using the symplectic form and project onto $[11]$. In a basis adapted to $A$, antisymmetrizing the tensor representing the projection $x\mapsto x_A$ gives $\pm2\omega_A$. This bivector is nonzero modulo $\C\omega$ when $0<h<g$. The boundary twist gives a scalar and projects to zero, so the map descends to $\K_{g,*}$. It factors through the coinvariants since $\I_{g,*}$ acts trivially on the target. Every essential separating twist of the marked surface lifts to one of the twists just tested. Complete reducibility and the distinct highest weights now give the decomposition and the required projections.
\end{proof}

\begin{lemma}[Orbit lemma]\label{orbitspan}
For either surface convention above, an essential separating twist $T$ and a finite-index subgroup $\Delta\le\Gamma$, one has
$$
 \operatorname{span}_{\C}\{[\delta T\delta^{-1}]\mid\delta\in\Delta\}=M(S).
$$
\end{lemma}
\begin{proof}
Let $W$ denote the span on the left. The symplectic image of $\Delta$ has finite index in $\Sp_{2g}(\Z)$ and hence is Zariski dense. For example, it contains a positive power of each integral transvection, so its closure contains the corresponding one-parameter groups. Since each irreducible constituent in Lemma~\ref{coinvar} occurs once and every projection of $[T]$ is nonzero, $W$ maps onto $M(S)_{\I(S)}$. Every $u\in\I(S)$ has a positive power in $\Delta$ preserving $W$. Its unipotent action is a polynomial in the action of that power by the finite logarithm and exponential formulas. Hence $W$ is $\I(S)$-stable. The quotient $M(S)/W$ equals its own product with the augmentation ideal and is killed by a power of this ideal. Thus $W=M(S)$.
\end{proof}

\begin{lemma}\label{sepconnected}
The graph of essential separating curves, with edges for disjointness, is connected for a closed surface with or without one marked point.
\end{lemma}
\begin{proof}
In the closed case use \cite[Theorem 1.2]{PutmanConnectivity}. A path in the closed graph lifts starting at any chosen lift of its first vertex. For each successive edge choose disjoint representatives with the prescribed first representative and move the second off the point. Any two lifts of the same vertex differ by point pushing, by the Birman sequence and isotopy extension.

Fix a curve $c$ cutting off a handle away from the marked point. Use based generators of the closed surface group obtained from a system of $g$ disjoint handles, one bounded by $c$, with paths to them in the complementary punctured sphere. For each such generator, supported in one handle together with its access path, a third handle can be chosen different from that handle and the handle bounded by $c$. Its boundary is disjoint from $c$ and is fixed by the push. This gives a path of length at most two from $c$ to the pushed curve. Concatenation of translates joins $c$ to every vertex in its fibre. Lifting a closed-surface path from any other vertex to the projection of $c$ finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thB}]
For the closed and pointed cases choose finitely many essential separating twists generating $\K(S)$. Such a choice follows from finite generation and generation by separating twists \cite{JohnsonII,PutmanJohnson}, by expanding any finite generating set into these twists. Enlarge this family along finitely many paths in the graph of Lemma~\ref{sepconnected}.

Let $\alpha\colon\K(S)\to\R$ be a nonzero character. Let $E$ be the complex Zariski closure of the image of $\Gamma$ on $M(S)$ and take $\Delta$ to be the inverse image of $E^\circ$. For each selected twist $T$ the regular function $e\mapsto\alpha(e[T])$, using the complex-linear extension of $\alpha$, is nonzero somewhere on $E^\circ$ by Lemma~\ref{orbitspan}. The identity component is irreducible and the image of $\Delta$ is dense in it. Thus there exists one $\delta\in\Delta$ such that all the selected twists conjugated by $\delta$ have nonzero character value. Orient the generators positively. Disjointness gives commuting edges and Lemma~\ref{positive} yields $[\alpha]\in\Sigma^1(\K(S))$. The BNS theorem proves finite generation of every subgroup between $\K(S)'$ and $\K(S)$.

For a nontrivial character $\eta$ with $H^1(\K(S),\C_\eta)\ne0$, inflation--restriction gives a nonzero equivariant map $H_1(\K(S)',\C)\to\C_\eta$ since a nontrivial character of an abelian group has zero cohomology. There are finitely many such weights by finite dimensionality. If $\eta$ has infinite image, choose a nonzero homomorphism $\eta(\K(S))\to\R$ and compose with $\eta$ to get a nonzero real character. Choose a conjugated generating set as above. Every generator then has $\eta(T)\ne 1$, so in an affine action with linear part $\eta$ it has a unique fixed point. Commutation identifies the fixed points along the connected graph. The action has a global fixed point, contradicting the nonvanishing of cohomology.

For a surface with one boundary component, capping maps $\K_g^1$ onto $\K_{g,*}$ with cyclic central kernel. The induced map on commutator subgroups is onto with cyclic kernel. Thus $(\K_g^1)'$ is finitely generated, and all intermediate subgroups are finitely generated because $\K_g^1$ is. If $\eta$ is nontrivial on the central twist, its unique fixed point is global. Otherwise, for $\eta\ne1$ the cocycle value on the central twist is invariant and thus zero, so the action descends to $\K_{g,*}$. This proves the assertion on characters for the boundary case.

Finally, for $S\in\{\Sigma_g,\Sigma_{g,*},\Sigma_g^1\}$ the commutator identities for automorphisms acting trivially on successive nilpotent quotients give $[\mathcal J_i(S),\mathcal J_j(S)]\subseteq\mathcal J_{i+j}(S)$ (in the outer case one chooses representatives acting trivially on the corresponding quotient). Thus $\K(S)'\subseteq\mathcal J_4(S)\subseteq\mathcal J_3(S)\subseteq\K(S)$.

For the lower central series let $P$ be the quotient of $\I(S)/\gamma_4\I(S)$ by its finite torsion subgroup. This is a torsion-free finitely generated nilpotent group of class at most three. Since $\K(S)/\I(S)'$ is finite, the image of each element of $\K(S)$ in $P$ has a positive power in $\gamma_2 P$. The subgroup $\gamma_2 P$ is abelian. If $x^m,y^n\in\gamma_2P$ for positive $m,n$, then $[x^m,y^n]=1$. First reduce modulo $\gamma_3P$ to get $[x,y]^{mn}\in\gamma_3P$. Since $\gamma_3P$ is central and $[x,y]$ belongs to $\gamma_2P$, we obtain $[[x,y],z]^{mn}=1$ for every $z\in P$. Torsion-freeness makes $[x,y]$ central. Now $1=[x^m,y^n]=[x,y]^{mn}$ implies $[x,y]=1$. Therefore $B=\K(S)'\cap\gamma_4\I(S)$ has finite index in $\K(S)'$ and is finitely generated. The group $\gamma_4\I(S)/B$ embeds into $\K(S)/\K(S)'$ because $\gamma_4\I(S)\le\I(S)'\le\K(S)$. Thus $\gamma_4\I(S)$ is finitely generated. Every subgroup of the finitely generated nilpotent group $\I(S)/\gamma_4\I(S)$ is finitely generated, as required.
\end{proof}

\section{Unitary twists and exceptional directions}\label{sec:twists}
Let $G$ be a finitely generated group. For $a\in X(G)=\Hom(G,\R)$ and a unitary representation $U$ on a complex Hilbert space set
$$
 \rho_a(g)=e^{-a(g)}U(g),\qquad
 \exc(G)=\{a\in X(G): H^1(G;\rho_a)\ne0\text{ for some }U\}.
$$
The exceptional set $\exc(G)$ uses ordinary group cohomology. A cocycle $b(gh)=b(g)+\rho_a(g)b(h)$ gives the action $g\cdot v=\rho_a(g)v+b(g)$. A common fixed point $p$ means exactly $b(g)=(I-\rho_a(g))p$. If $a(s)\ne0$, the operator $I-\rho_a(s)$ is invertible by a geometric series, using $s^{-1}$ if necessary. This gives a unique local origin and also proves that coboundaries are closed in the topology of convergence on generators.

At $a=0$ the condition $0\notin\exc(G)$ is equivalent to property (T), by the Delorme--Guichardet theorem \cite{BHV}. Restricting the test at zero to finite-image representations gives vanishing of the first Betti number of every finite-index subgroup, by Shapiro's lemma and the regular representation of a finite quotient. The other end of the parameter space tests finite generation of normal subgroups with abelian quotient. These tests may be applied to different groups. In particular for a perfect mapping class group the only parameter is zero. Its Torelli subgroup has a large space of parameters.

We use the right Cayley edges $x\to xs$ of Section~\ref{sec:path} and now write $G$ for the group in Theorem~\ref{thm:radial}.

\begin{proof}[Proof of Theorem~\ref{thm:radial}]
Choose a finite generating family $S$ with $h(s)>0$ for all $s\in S$. This can be done by keeping one positive generator $s_0$ and multiplying each of the others on the left by a sufficiently large power of $s_0$. Suppose (1) holds. Join $s_0$ to each $s$ by a path at height at least $\min(h(s_0),h(s))$, by translating the nonnegative graph by the lower endpoint. The paths have bounded length $L$ and all their vertices have height at least $\epsilon>0$ even for characters $h'$ near $h$.

Consider any action by similarities of ratios $e^{-th'(g)}$ on a nonempty complete metric space. Let $p$ be the fixed point of $s_0$ and let $D=\max_{s\in S}d(p,sp)$. Under $x\mapsto xp$ each step on a chosen path has length at most $e^{-t\epsilon}D$. For a backwards step evaluate the ratio at its other endpoint. Hence $D\le L e^{-t\epsilon}D$. This proves (2), which implies (3).

Suppose now that (1) fails. For each $r\in\R$ let $\mathcal C_r$ be the set of components of the full subgraph $h\ge r$. Give
$$
 \Omega=\{(r,C):C\in\mathcal C_r\}
$$
Lebesgue measure in $r$ and counting measure in the fibre. Formally, enumerate $G$ and label a component by its least vertex index. Membership is Borel by the countable list of finite paths. This is a standard $\sigma$-finite space. The action $g(r,C)=(r+h(g),gC)$ preserves measure. Let $U_h$ be its Koopman representation on $L^2(\Omega)$. Matrix coefficients along $s_0^k$ tend to zero by approximation with functions supported on bounded height intervals. This excludes finite-dimensional subrepresentations.

For fixed $t>0$ use the formal vectors
$$
 F(x)(r,C)=e^{-tr}\mathbf 1_{\{x\in C\}} .
$$
Although $F(x)$ need not be square integrable, $F(x)-F(y)$ is. It vanishes below the minimum height on a finite path joining $x$ to $y$, and above the maximum of the endpoint heights. At each level at most two coordinates occur. The identity
$F(gx)=e^{-th(g)}U_h(g)F(x)$ shows that $b(g)=F(g)-F(1)$ is a cocycle.

Choose $g$ of nonnegative height disconnected from $1$ at level zero. For $0<r\le kh(s_0)$ the vertices $s_0^k,gs_0^k$ are in distinct components at level $r$. Otherwise the two strings of powers would complete a path at level zero. Thus
$$
 \|b(s_0^k)-b(gs_0^k)\|^2\ge 2\int_0^{kh(s_0)}e^{-2tr}\,dr\longrightarrow 1/t .
$$
For a coboundary the difference tends to zero. Finally, for a finitely generated subgroup of $\ker h$, choose paths from $1$ to its generators and a common lower bound $-M$ on their heights. Below $-M$ this subgroup preserves the component of $1$. Truncating $F(1)$ to $r\ge-M$ therefore gives a square-integrable cobounding vector, up to sign, on that subgroup.
\end{proof}

\begin{cor}\label{cor:bounded}
If $G'\le D\le G$, then
$$
 D\text{ is finitely generated}\quad\Longleftrightarrow\quad
 \exc(G)\cap X(G/D)\text{ is bounded}.
$$
If every nonzero character has unbounded automorphism orbit, $G'$ is finitely generated exactly when $\exc(G)\subseteq\{0\}$.
\end{cor}
\begin{proof}
Use the Bieri--Neumann--Strebel theorem \cite{BNS,Strebel} on the character sphere of $G/D$ and a finite subcover of the neighbourhoods in Theorem~\ref{thm:radial}. The exceptional set is invariant under automorphisms.
\end{proof}

\begin{cor}[Coefficients extending to a larger group]\label{cor:banach}
Suppose $G'$ is finitely generated. Let $\sigma$ be a representation of $G$ by bounded invertible operators on a complex Banach space. Suppose a subgroup of $\operatorname{Aut}(G)$ has unbounded orbits on the nonzero elements of $X(G)$ and the orbit of $\sigma$ up to bounded equivalence is finite. Then
$$
 H^1(G;\chi\sigma)=0\qquad
 \text{for every character }\chi:G\to\C^\times\text{ with }|\chi|\ne1 .
$$
\end{cor}
\begin{proof}
The good-direction path proof works for $e^{-th}u\sigma$ for every unitary scalar character $u$. Choose $t$ so the linear part at $s_0$ has norm below one. In the path estimate multiply the bound by the maximum of $\|\sigma(x)\|$ over the finitely many relevant vertices. These choices are uniform in $u$. Compactness of the character sphere gives boundedness of the exceptional log absolute values. The stabilizer of the equivalence class has finite index and thus still has unbounded nonzero orbits. The exceptional set is invariant under it.
\end{proof}

\lead{Comparison}
Brown's tree criterion \cite{Brown} and Sikorav's Novikov homology criterion \cite{Sikorav,Suciu} also characterize the invariant. For finite-dimensional twisted tropical bounds see Liu and Suciu \cite{LS}. Here the coefficient class is essential. The following two examples distinguish dimension and scale.

\lead{Dimension}
In $(\bigoplus_{\Z}\Z/2)\rtimes\Z$ the lamp group is infinitely generated. For any nonzero real character every finite-dimensional unitary twist has zero first cohomology. Indeed the increasing finite lamp groups have nested nonempty affine fixed spaces, which stabilize by dimension. The common fixed space is invariant under the shift, and one of the two shifts contracts. Nevertheless an infinite-dimensional witness exists on each of the two rays, since the rays are exchanged by reflection.

\lead{Scale}
For $G=\langle s,x\mid sxs^{-1}=x^m\rangle$, $m\ge2$, put $h(s)=1$ and $h(x)=0$. Then
$$
 \exc(G)=[-\log m,\infty)h .
$$
For $t\ne0$ set $\lambda=e^{-t}$ and normalize $b(s)=0$. The only equation on $v=b(x)$ is $\lambda U(s)v=\sum_{j=0}^{m-1}U(x)^jv$, forcing $\lambda\le m$ for a nonzero solution. At equality use the trivial $U$. For $0<\lambda<m$ on $\ell^2(\Z)$ take
$$
 U(s)e_k=e_{k+1},\quad U(x)e_k=\alpha_k e_k,\quad
 \alpha_k=\exp(2\pi i/m^{k+1}),\quad v_k=\lambda^k(1-\alpha_k).
$$
Then $\alpha_{k-1}=\alpha_k^m$, $v_k=0$ for $k<0$, and $v$ is a nonzero square-summable solution. The normalization excludes coboundaries. At zero use the trivial representation with cocycle $h$.

\begin{prop}[A test at a fixed parameter]\label{prop:fox}
For $a\ne0$ it suffices in the definition of $\exc$ to test irreducible unitary representations. Vanishing for all $U$ is certified by a finite set of relator equations over the maximal group $C^*$-algebra.
\end{prop}
\begin{proof}
Choose generators $s_0,\ldots,s_d$ with $a(s_0)\ne0$ and normalize $b(s_0)=0$. The case $d=0$ is immediate. For a relator $w$ form its row $D_w\in M_{1,d}(\C G)$ by summing in column $j$ the terms $\pm e^{-a(x)}[x]$ for occurrences of $s_j^{\pm1}$, $j>0$. Take the prefix $x$ before a positive letter and after a negative one. The equations $U(D_w)(b(s_j))_{j>0}=0$ are necessary and sufficient for the cocycle to descend. No nonzero normalized solution is principal.

In $M_d(C^*_{\max}G)$ take a norm-convergent sum $A=\sum c_w D_w^*D_w$ with every $c_w>0$. If $A$ is invertible, a finite partial sum is invertible. Otherwise the states vanishing on $A$ form a nonempty closed face of the state space, by evaluation at zero on the algebra generated by $A$ and the identity, followed by positive extension. An extreme point gives an irreducible GNS representation with a unit vector killed by $A$. By the matrix units this representation is the matrix amplification of an irreducible representation of $C^*_{\max}G$. Its vector solves every row equation. This is a spectral criterion, with no assertion of algorithmic decidability.
\end{proof}

\section{Fixed points from polygon relations}
Consider a word $s_1\cdots s_r$ in generators and their inverses. Assume that its product commutes with $s_1$. Put $F_i=s_1\cdots s_i$ and $F_0=1$. If each letter has a unique centre $p_i$, put $p_{r+1}=p_1$. There is a closed polygon with consecutive vertices
$$
 q_{i-1}=F_{i-1}p_i=F_ip_i,\qquad q_i=F_ip_{i+1}.
$$
Indeed $F_r$ preserves the fixed point of $s_1$. In an affine action with linear part $R$ this gives
$$
 \sum_{i=1}^r R(F_i)(p_{i+1}-p_i)=0.
$$
For a presentation and a specified linear representation, the polygon equations on all defining relators are sufficient as well. Prescribe $b(s)=(I-R(s))p_s$ and use the same centre for inverses. Each relator then has zero translation and identity linear part.

\begin{prop}[Quantitative polygon criterion]\label{thm:polygon}
Take a finite generating family on which $h$ is everywhere nonzero. Choose finitely many words as above, of lengths at most $r$ and total height zero. In each word suppose the heights of the nonempty prefixes have a unique minimum, separated from every other height by at least $\delta>0$. Join the generator labels just before and after this corner, ignoring inversion and reading cyclically. If the graph is connected of diameter $d$, every action by similarities of ratios $e^{-th}$ on a nonempty complete metric space has a common fixed point whenever
$$
 d(r-1)e^{-t\delta}<1,\qquad t>0 .
$$
In particular $[h]\in\Sigma^1(G)$.
\end{prop}
\begin{proof}
Write $D$ for the diameter of all centres. At the minimum $i$ the triangle inequality along the rest of the polygon gives
$$
 e^{-th(F_i)}d(p_i,p_{i+1})\le
 (r-1)e^{-t(h(F_i)+\delta)}D.
$$
Sum the resulting bounds along shortest graph paths. This forces $D=0$. Apply Theorem~\ref{thm:radial}.
\end{proof}

The qualitative minimum criterion for defining relators is classical, see Garner Garille and Meier \cite{GM} and Strebel \cite[Proposition B2.15]{Strebel}. The estimate here keeps the scale and allows products centralizing a letter.

For example, apply this estimate to the pentagons of Lemma~\ref{pent}, using both signs. The diameter of the graph is at most $22$ by the breadth-first computation in Proposition~\ref{check}. Thus every action of $\I_3$ by similarities of ratios $e^{-th_0}$ on a nonempty complete metric space has a unique global fixed point for $t>\tfrac12\log(88)$. For arbitrary nonzero real characters of $\I_3$ one obtains the same conclusion for every $t>0$. Indeed a symplectic change makes the height inequalities hold with arbitrarily large gaps by the degree-three limit in the proof of Theorem~\ref{thA}.

\section{Commuting subgroups of the free-group Torelli group}
Call an element of a group acting on a set \emph{rigid for the action} if it has a unique fixed point. A similarity with ratio different from one on a complete metric space is rigid. In an affine Hilbert action at the unitary parameter, invertibility of $I-U(s)$ is sufficient for rigidity.

\begin{prop}[Gluing criterion]\label{thm:glue}
Suppose $G$ is generated by subgroups $P_i$. In each $P_i$ suppose there are commuting subgroups $L_i,R_i$ whose product is normal in $P_i$. For an action on a nonempty set assume each of $L_i,R_i$ contains a rigid element. Connect $i$ and $j$ when some rigid element of $P_i$ commutes with some rigid element of $P_j$. If this graph is connected, $G$ has a unique fixed point.
\end{prop}
\begin{proof}
Commuting rigid elements have the same centre, since each preserves the singleton fixed by the other. Thus $L_i$ fixes the centre of the chosen element of $R_i$ and conversely. Their product has a unique fixed point. Normality forces $P_i$ to preserve it. The edges identify these points.
\end{proof}

One can also use a subgroup with a rigid central element as a vertex, taking both subgroups cyclic. A subgroup fixing the common point may be added afterwards. In particular the centralizer of any rigid element fixes its point. Proposition~\ref{thm:glue} makes no finite generation assumption on $L_i,R_i$.

\begin{cor}[An algebraic criterion]\label{cor:orbits}
Let $G$ be finitely generated. Fix finitely many subgroups and commuting pairs as above, with a connected graph, and designate the finitely many elements required to be rigid. Suppose a group of automorphisms acts on $H_1(G;\R)$ with irreducible Zariski closure as a variety. If the orbit of each designated class spans $H_1(G;\R)$, then $G'$ is finitely generated and $\exc(G)\subseteq\{0\}$.
\end{cor}
\begin{proof}
For any nonzero $h$ each required inequality $h(\alpha s)\ne0$ gives a nonempty Zariski open set in the closure. Their intersection meets the automorphism image. Apply the gluing criterion to the translated data and then Theorem~\ref{thm:radial}. The same proof works separately on different families of characters when the individual open conditions are verified there.
\end{proof}

\subsection*{The free-group Torelli groups}
Let $F_n$ be free on $x_1,\ldots,x_n$. Let $A=\IA_n$ be the kernel of the action of $\operatorname{Aut}(F_n)$ on $H=F_n^{\rm ab}$, and $B=\IO_n=A/\operatorname{Inn}(F_n)$. Write $[x,y]=xyx^{-1}y^{-1}$. We give one argument for all $n\ge3$.

\begin{prop}\label{prop:free}
Let $G=\IA_n$ or $\IO_n$, with $n\ge3$, and let $0\ne h\in X(G)$. Every action by similarities of ratios $e^{-h}$ on a nonempty complete metric space has a unique fixed point. In particular $G'$ is finitely generated.
\end{prop}
\begin{proof}
It suffices to prove the assertion for $A$, by pulling actions back along $A\to B$. We spell out the simultaneous choice of basis, as testing a single generic character would not suffice.

Use the Magnus generators $C_{ij}$ conjugating $x_i$ by $x_j$ and $M_{ijk}$ multiplying $x_i$ on the right by $[x_j,x_k]$, fixing all other generators. Indices in each symbol are distinct. Write $D_j$ for conjugation of all generators by $x_j$. In particular $D_j=\prod_{i\ne j}C_{ij}$. In the Johnson identification
$$
 A^{\rm ab}=H^*\otimes\bigwedge^2 H,\qquad
 \tau(\phi)(e_i)=\phi(x_i)x_i^{-1}\bmod \gamma_3F_n,
$$
the two kinds of generators have classes
$$
 c_{ij}=e_i^*\otimes(e_j\wedge e_i),\qquad
 m_{ijk}=e_i^*\otimes(e_j\wedge e_k).
$$
Indeed these are a basis up to the order of $j,k$ in $m_{ijk}$, and the formula is equivariant for changes of free basis. See Papadima and Suciu \cite[Sections~8--9]{PapadimaSuciuJohnson}. The notation $\gamma_j$ denotes the lower central series.

\lead{Choosing the basis}
Signed permutations of determinant one permute each kind of tensor transitively up to sign. If $h$ vanished on the whole $\mathrm{SL}_n(\Z)$-orbit of one $c_{ij}$, it would vanish on every $c_{ij}$. The shear $e_i\mapsto e_i+e_k$ sends $c_{ij}$ to $c_{ij}+m_{ijk}$, so $h$ would be zero.

If $h$ kills the inner automorphisms, it cannot vanish on the entire orbit of any $m_{ijk}$ either. Otherwise it kills every $m$, and the shear $e_k\mapsto e_k+e_i$ sends $m_{ijk}$ to
$$
 m_{ijk}+c_{ij}-c_{kj}-m_{kji}.
$$
Thus $h(c_{ij})$ is independent of $i$ for fixed $j$. Their sum is $h(D_j)=0$, again a contradiction. If $h$ is nonzero on the inner group, the orbit of each $D_j$ has some nonzero value by signed permutations. In either case all required nonvanishings hold simultaneously after one change of basis, since $\mathrm{SL}_n$ is irreducible and $\mathrm{SL}_n(\Z)$ is Zariski dense. Such a change lifts to a free basis change.

\lead{When the inner group has nonzero height}
All $D_i$ and $C_{ij}$ are now rigid. For $i\ne j$ choose $k$ distinct from both. Since $C_{ki}$ fixes $x_i,x_j$, it commutes with both $D_i,D_j$. Thus all $D_i$ have a common centre. Each Magnus generator fixes some basis letter and therefore commutes with the corresponding inner automorphism. It fixes that centre.

\lead{When the inner group has height zero}
All $C_{ij}$ and $M_{ijk}$ are now rigid. Let $E_i$ be the free factor on the other letters. Put
$$
 P_i=\{(u,v)\in E_i\times E_i:\bar u=\bar v\in E_i^{\rm ab}\},
 \qquad x_i\longmapsto u^{-1}x_iv ,
$$
fixing $E_i$ pointwise. This is an embedding by free product normal form and componentwise composition. The $P_i$ generate $A$ by Magnus. The subgroups
$$
 L_i=E_i'\times1,\qquad R_i=1\times E_i'
$$
commute and are normal in $P_i$. For $w=[x_j,x_k]$ in $E_i$ the elements $(w,1),(1,w)$ have opposite nonzero heights, by their Johnson classes $-m_{ijk},m_{ijk}$. Thus $P_i$ has a unique centre. Finally $C_{ik}$ and $C_{jk}$ commute for $k\notin\{i,j\}$, since they change different letters and fix the common conjugating letter. They are rigid, so Proposition~\ref{thm:glue} identifies all the centres. In rank three these two elements even become inverses in $B$.

Theorem~\ref{thm:radial} now gives the full character sphere in both cases. Apply the BNS theorem.
\end{proof}

For example, Corollary~\ref{cor:banach} applies to every Banach representation of $\IA_n$ extending to $\operatorname{Aut}(F_n)$. The integral special linear group acts on characters with unbounded nonzero orbits. Indeed a bounded orbit would be fixed by every elementary one-parameter unipotent subgroup, by polynomial growth on its integral points. No nonzero invariant covector exists, as is already seen from the diagonal torus on the displayed tensor basis.

\lead{An independent check using positive paths}
In the second case orient the Magnus generators positively. Choose positive $l\in L_i$, $r\in R_i$, with $r$ an oriented Magnus generator. For an oriented partial conjugation $c\in P_i$ put $z=crc^{-1}$. Adjoin $l,z$ to the generating list. The path
$$
 r,\quad rl,\quad l,\quad lz,\quad z,\quad zc=cr,\quad c
$$
uses generator edges at strictly positive heights, since $l$ commutes with $r,z$. Every other positive right multiplier in the list commutes with $l$. The commuting pairs linking different indices give positive paths between the lists. In the first case the nonzero inner elements connect the partial conjugations. A zero-height Magnus element $s$ commuting with a positive $D_i^{\pm1}=d$ may be replaced by $sd$, which also commutes with $d$. Thus in both cases one obtains a finite positive generating list joined by strictly positive paths containing all added generators. This suffices directly for $\Sigma^1$. At any negative valley of a word path, replace the two incident edges by the translate of the positive path between their upper labels. Replacing all lowest valleys raises the minimum by a uniform positive amount, since the list and chosen paths are finite. Iteration joins any two nonnegative endpoints above zero.

\lead{What the two multiplications accomplish}
Inside one $P_i$ the two commuting subgroups may be infinitely generated. The proof uses only one element on each side and the fact that the left and right sides are preserved under conjugation. The two individual elements need not be central in $P_i$. This provides a way to use commutation even when the commuting graph on the original generators is inadequate.

\section{The contribution of inner automorphisms}
To finish Theorem~\ref{thm:free} we calculate which classes from the inner automorphism group survive in the abelianization of $\IA_n^\prime$. The answer involves exactly two lower central degrees.
\label{sec:freegroups}

Let $F=F_n$ be free on $x_1,\ldots,x_n$, with $n\geq 3$. Write $A=\mathrm{IA}_n$ for the kernel of the action of $\operatorname{Aut}(F)$ on $F^{\mathrm{ab}}$, let $D=\operatorname{Inn}(F)$ and put $B=A/D=\mathrm{IO}_n$. Identify $F$ with $D$ by $x\mapsto D_x$, where $D_x(y)=xyx^{-1}$. We use $[x,y]=xyx^{-1}y^{-1}$, primes for derived subgroups and $\gamma_j$ for the lower central series. Homology in this section has integral coefficients.

Gaifullin \cite[Theorem B]{Gaifullin} proves that $H_1(B')$ is finitely generated and raises in Section~15 the corresponding question for $H_1(A')$ in rank three. The difficulty is that $H_1(D')$ has infinite rank. The following calculation identifies exactly what survives from it. The key is to apply two elementary automorphisms in opposite orders. This allows an index used by the commutator to serve also as the index of a moving generator.

\begin{prop}\label{thm:innercomparison}
For $n\geq 3$ one has $[A',D']=A''\cap D=\gamma_4 D$. There is a natural exact sequence
$$
 0\longrightarrow \gamma_2F/\gamma_4F
 \longrightarrow H_1(A')\longrightarrow H_1(B')\longrightarrow 0
$$
which splits as a sequence of abelian groups. The map $H_2(A')\to H_2(B')$ is surjective.
\end{prop}

\begin{proof}
Write $\mathcal A_j=\ker(\operatorname{Aut}(F)\to\operatorname{Aut}(F/\gamma_{j+1}F))$.
We use the standard Andreadakis identities
$[\mathcal A_i,\mathcal A_j]\subseteq\mathcal A_{i+j}$ and
$[\mathcal A_i,\gamma_j F]\subseteq\gamma_{i+j}F$ in the semidirect product. Also $D\cap\mathcal A_j=\gamma_jD$ since the centre of $F/\gamma_{j+1}F$ is its last lower central term. Thus $D\cap A'=D'$ and
$$
 [A',D']\ \subseteq\ A''\cap D\ \subseteq\ \gamma_4D .
$$

Consider the coinvariants $M=D'/[A',D']=H_1(D')_{A'}$ with additive notation. The conjugation action of $A$ on $M$ factors through $A^{\mathrm{ab}}$, so all its operators commute. Put $D_i=D_{x_i}$, let $X_i$ denote its operator and write $m_{ia}$ for the image of $[D_i,D_a]$. The $m_{ia}$ generate $M$ over $\mathbb Z[D^{\mathrm{ab}}]$ by normal generation of $D'$ in $D$.

For $r\ne s$ choose $S_{i,rs}\in A$ fixing the generators other than $x_i$ and sending
$$
 x_i\longmapsto [x_r,x_s]^\epsilon x_i.
$$
If $i\notin\{r,s\}$ take $\epsilon=1$. If $i=s$ take the same sign, giving conjugation by $x_r$. If $i=r$ take $\epsilon=-1$, giving conjugation by $x_s$. Equivariance of $x\mapsto D_x$ and the identity $[uv,w]=u[v,w]u^{-1}[u,w]$ give
$$
 (S_{i,rs}-1)m_{ia}=\epsilon(1-X_a)m_{rs}\quad(i\ne a),
 \qquad (S_{i,rs}-1)m_{uv}=0\quad(i\notin\{u,v\}).
$$

Now fix any $a,b$ and $r\ne s$. Choose $i=b$ if $a\ne b$, and any $i\ne a$ otherwise. Take $j\notin\{i,a\}$, so $j\ne b$. Then
$$
 (S_{j,rs}-1)(S_{i,jb}-1)m_{ia}
    =\pm(1-X_a)(1-X_b)m_{rs}.
$$
In the reverse order the left side is zero. Hence the square of the augmentation ideal of $\mathbb Z[D^{\mathrm{ab}}]$ kills $M$. Equivalently the image of $[D,[D,D']]$ in $M$ vanishes. This proves the reverse inclusion. The argument extends the nilpotence calculation of
Papadima and Suciu \cite[Lemma~10.3]{PapadimaSuciuJohnson}, where $n\geq5$ provides a spare index outside $\{a,b,r,s\}$.

The five-term sequence for $1\to D'\to A'\to B'\to1$ contains
$$
 H_2(A')\longrightarrow H_2(B')\longrightarrow M
 \longrightarrow H_1(A')\longrightarrow H_1(B')\longrightarrow 0 .
$$
The equality $[A',D']=A''\cap D$ shows that the map $M\to H_1(A')$ is injective, proving both assertions about the maps.

To see the splitting, consider the homomorphism
$$
 A'\longrightarrow (\gamma_3F/\gamma_5F)^n,\qquad
 \phi\longmapsto \big(\phi(x_i)x_i^{-1}\bmod\gamma_5 F\big)_i .
$$
Indeed $A'\subseteq\mathcal A_2$ acts trivially on the abelian group $\gamma_3F/\gamma_5F$. The map therefore factors through $H_1(A')$. On $\gamma_2F/\gamma_4F$ it sends $y$ to $([y,x_i])_i$. For $\mathfrak L_j=\gamma_j F/\gamma_{j+1}F$ its two graded maps are
$$
 \mathfrak L_j\longrightarrow \mathfrak L_{j+1}^n,\quad v\longmapsto ([v,\bar x_i])_i
 \qquad(j=2,3).
$$
Both remain injective modulo every prime. Indeed the free Lie ring theorem identifies the graded Lie ring of $F$ with the free Lie ring on the $\bar x_i$, whose homogeneous pieces are free abelian. Over any prime field the resulting free Lie algebra embeds in the free associative algebra, where only scalars commute with all the variables. The two filtrations remain exact modulo each prime because their quotients are free abelian. Consequently the map on $\gamma_2F/\gamma_4F$ is a primitive embedding of free abelian groups of finite rank. Choose an integral left inverse and compose with the displayed map on $H_1(A')$. This gives the required retraction, with no equivariance assertion.
\end{proof}

\begin{cor}
For $n\geq3$ there is a noncanonical isomorphism
$$
 H_1(\mathrm{IA}_n')\cong H_1(\mathrm{IO}_n')\oplus
 \mathbb Z^{\binom n2+(n^3-n)/3}.
$$
In particular $H_1(\mathrm{IA}_3')$ is finitely generated, with eleven additional free generators and the same torsion as $H_1(\mathrm{IO}_3')$. Both $H_2(\mathrm{IA}_3')$ and its $\mathrm{IA}_3$-coinvariants contain free abelian subgroups of infinite rank. Consequently $\IA_3'$ and $\IO_3'$ are finitely generated but neither is finitely presented.
\end{cor}
\begin{proof}
Apply the Witt rank formula in degrees two and three, Proposition~\ref{prop:free} and \cite[Theorem~B]{Gaifullin}. The surjection in degree two remains surjective on coinvariants by equivariance. Corollary~1.14 of \cite{Gaifullin} supplies infinite independent families in both targets, and any lifts of these families remain independent. A finitely presented group has finitely generated second integral homology by the Hopf formula.
\end{proof}

\section*{Verification of the finite calculations}
The proof of Theorem~\ref{thA} uses the integer check in Proposition~\ref{check}. The script \texttt{checks/verify.py} starts from the six columns of $P$, reconstructs \eqref{points}, and also checks all $2^5$ choices of signs for each triple. Exactly two opposite choices give sum zero. This provides a second check on Lemma~\ref{signs} at the chosen character. The auxiliary \texttt{checks/degree\_four.py} verifies Lemma~\ref{cas} over $\Q$. It realizes $V$ by primitive trivectors, generates the highest-weight summand $[311]$ in the kernel of $V\otimes\ext^2V\to\ext^3V$ by lowering operators, and tests the first two slots for symmetry. The resulting antisymmetrization has rank $14\cdot216=3024$.

The script \texttt{checks/small\_ranks.py} checks the four evaluations of Proposition~\ref{prop:small} and the analogous genus-three evaluation. All scripts use exact arithmetic.

\begingroup
\raggedright
\IfFileExists{mcgsiam.bst}{\bibliographystyle{mcgsiam}}{\bibliographystyle{siam}}
\bibliography{biblio}
\endgroup
\end{document}